\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{iftex}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx,needspace}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\else
  \usepackage{fontspec,unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Finite reference designs for inverse Bloch spectroscopy},pdfauthor={Mark Gladden},pdfsubject={C180 / A62U7-001; private final manuscript}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\spanR}{span_{\mathbb R}}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Real}{Re}

\DeclareMathOperator{\diag}{diag}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb T}
\newcommand{\ee}[1]{e^{2\pi i #1}}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\fin}{\mathrel{\sim_{\mathrm{fin}}}}
\newcommand{\one}{\mathbf 1}
\title{Finite reference designs for inverse Bloch spectroscopy}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{27 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We recover a real periodic potential from the counted eigenvalue multiset of one fixed-character Bloch fiber of a reference-augmented operator. Both competitors share the marked metric, prescribed support envelope, character, reference frequencies and assigned phases. In dimension $d\ge3$, for $M$ target frequency pairs with at most $m$ on any reciprocal line, $2M+2m$ real reference waves suffice. Two cubic quadratures in the same operator determine arbitrary complex target coefficients and strictly positive reference gains, even when those gains are unknown. From the full exact spectrum, even up to finite discrepancies, a single explicit character separates the required winding profiles despite length degeneracies. This yields the projected powers and centered third heat jets used by the checked finite inverse. Separately, an analytic theorem gives a finite ordered prefix and a global H\"older inverse on a promised compact semianalytic family under a fixed cumulative edit budget. Its cutoff, exponent and constants are non-effective. The complete spectral bridge and the finite-prefix theorem are analytic; Lean checks the inverse from supplied projected data.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Private manuscript for review. Formal scope: Section~\ref{sec:formal}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
A reference with prescribed frequencies and phases can turn hidden Fourier phases into measurable correlations even if its positive gains are unknown. The reference and the target are present together in one operator. Our input is the eigenvalue multiset of one fixed flat-holonomy Bloch fiber.

The route is from the full exact counted spectrum to analytically decoded nonzero-winding coefficients, then to the Haar powers and full centered third jets used by the finite inverse. This works on any known marked flat metric in dimension at least three, including arbitrary length degeneracies. The separate finite-prefix theorem gives non-effective stability across the promised compact model; it is not a recipe for measuring those projected quantities with a finite instrument.

Wave transport, equal-length sums and directional potentials are classical~\cite{ERT1984I,ERT1984II,EskinRalston2006,Waters2015}. Eskin--Ralston--Trubowitz recover the classical Bloch family from the periodic spectrum for real analytic potentials with nondegenerate lengths; see Gordon et al., Remark~4.6~\cite{GordonGueriniKappelerWebb2008}. On even-dimensional tori with all Chern invariant factors one, their Theorem~1.2 recovers the even part at a fixed translation-invariant, weakly $\Z_2$-invariant connection with nondegenerate lengths. Theorem~1.3 recovers the potential from the labeled $L$-Bloch family without that length restriction. Here the data are one flat-holonomy fiber with designed references.

Veliev uses quadratic and cubic invariants for Fourier recovery under specific support, nonvanishing and phase hypotheses (Theorem~4) and proves a full-band result in a constrained rival class (Theorem~8)~\cite{Veliev2011}. Reference-assisted phase recovery also appears in fixed-energy scattering with different data and support assumptions~\cite{HohageNovikovSivkin2024}. Our finite-prefix proof adapts the classical clean-prefix strategy~\cite{BuserCourtois1990,ChangDeTurck1989,DaiWei1994} to ordered eigenvalues through crossings with one cumulative defect budget. The analytic ingredients and related finite scalar measurement results are discussed in Section~\ref{sec:finite} and Appendix~\ref{app:prefix}.

\section{Model and projected data}\label{sec:model}
\subsection{A marked torus and one measured fiber}
Use coordinates $x\in\R^d/\Z^d$ in a fixed ordered period basis. Let $G$ be its positive symmetric Gram matrix, and put $K=G^{-1}$. A winding $v\in\Z^d$ has squared length $Q(v)=v^{\mathsf T}Gv$, whereas a Fourier label $k\in\Z^d$ has squared reciprocal length $|k|_*^2=k^{\mathsf T}Kk$. Incidence $k\cdot v=0$ uses the primal--reciprocal pairing. It does not use $G$ to identify the two coordinate lattices.

At character $\alpha\in\R^d/\Z^d$, the boundary condition is $u(x+v)=\ee{\alpha\cdot v}u(x)$. In periodic gauge put $D_\alpha=-i\nabla+2\pi\alpha$ and define
\begin{equation}\label{eq:operator}
H_\alpha(V)=D_\alpha^{\mathsf T}K D_\alpha+V.
\end{equation}
It has common domain $H^2(\T^d)$ and a discrete, bounded-below spectrum for bounded real $V$. Write its ordered eigenvalues, including multiplicities, as $\lambda_1(V)\le\lambda_2(V)\le\cdots$. We write $\spec H_\alpha(V)\fin\spec H_\alpha(W)$ when deleting finitely many entries from each multiset makes them equal. The deletions need not preserve eigenvalue indices.

For the finite Fourier results we use
\begin{equation}\label{eq:character}
\alpha_j=\frac{\sqrt{p_j}}{2\pi}\pmod1,\qquad
\zeta_j=\ee{\alpha_j}=e^{i\sqrt{p_j}},
\end{equation}
where $p_1,\ldots,p_d$ are distinct primes. For $v\in\Z^d$, write $\zeta^v=\prod_{j=1}^d \zeta_j^{v_j}$. Any character with multipliers algebraically independent over $\Q$ also works. The prescription is independent of the metric and of all potential coefficients. Its role is exact separation; no numerical lower bound for the resulting determinants is asserted.

\subsection{Fourier support and reference phases}
Let $S\subset\Z^d\setminus\{0\}$ be finite and nonempty, with $S\cap(-S)=\varnothing$. Set
\begin{equation}\label{eq:support}
M=|S|,\qquad m=\max_{\ell}\,|S\cap\ell|,
\end{equation}
where $\ell$ ranges over real reciprocal lines through the origin. The unknown has the form
\begin{equation}\label{eq:payload}
F_z(x)=2\Real\sum_{h\in S}z_h\ee{h\cdot x}.
\end{equation}
The support is an envelope: any $z_h$ may vanish. Labels may be nonprimitive or collinear, and $S$ may span $\R^d$.

A reference set $\mathcal R$ and a prescribed function $p:\mathcal R\to\{0,1\}$ give
\begin{equation}\label{eq:reference}
R_g(x)=2\Real\sum_{r\in\mathcal R}g_r i^{p(r)}\ee{r\cdot x},
\end{equation}
with $g_r>0$. We measure $H_\alpha(\mu+F_z+R_g)$. The mean $\mu$ may be fixed or included among the unknowns. The directions and phases in \eqref{eq:reference} are prescribed; gains may be known or unknown. Both competitors use this same architecture.

\subsection{Actual projected functionals}
Let $U=F_z+R_g$, so $\avg{U}=0$, where $\avg{\cdot}$ denotes normalized Haar integration. For a rational real reciprocal subspace $E$, let $U[E]$ retain precisely the Fourier labels in $E$. Define
\begin{equation}\label{eq:jets}
\begin{aligned}
P_2(U[E])&=\avg{U[E]^2},\\
J_3(U[E])&=-\frac16\avg{U[E]^3}\\
&\quad-\frac1{12}\avg{(\nabla U[E])^{\mathsf T}K\nabla U[E]}.
\end{aligned}
\end{equation}
Thus $J_3$ includes the derivative term of the integrated third heat coefficient. The same physical cometric is used in every projection. These are functionals of actual Fourier polynomials, not independent formal observations.

\Needspace{14\baselineskip}
\section{Finite reference recovery}\label{sec:main}
\begin{theorem}[Reference design and projected inverse]\label{thm:design}
For $d\ge3$ and $S$ as above, there exist a reference set $\mathcal R$, a phase assignment $p$, and two distinct anchors $a_h^0,a_h^1$ for each $h\in S$, such that $|\mathcal R|=2M+2m$ and the following holds. Put $b_h^q=a_h^q+h$ and $P_h^q=\spanR\{h,a_h^q\}$. Each $P_h^q$ is proper. Among the reference directions it contains only those of $a_h^q,b_h^q$, and among the target labels it contains exactly the labels parallel to $h$. The reference lines are pairwise distinct and none is a target line. Its phases obey $p(a_h^q)=0$ and $p(b_h^q)=q$.

For any complex $z$ and positive $g$, the powers on all reference lines and the full $J_3$ values on each plane $P_h^q$ and its three constituent lines determine $z$ and $g$ uniquely. Explicitly, with
\begin{equation}\label{eq:residual}
\begin{aligned}
D_h^q={}&J_3(U[P_h^q])-J_3(U[\R h])\\
 &-J_3(U[\R a_h^q])-J_3(U[\R b_h^q]),
\end{aligned}
\end{equation}
one has
\begin{equation}\label{eq:inverse}
\begin{aligned}
g_r&=\sqrt{P_2(U[\R r])/2},\\
z_h&=-\frac{D_h^0}{2g_{a_h^0}g_{b_h^0}}
 -i\frac{D_h^1}{2g_{a_h^1}g_{b_h^1}}.
\end{aligned}
\end{equation}
\end{theorem}
All quantities in the theorem are centered. In particular, the target-line term in \eqref{eq:residual} is its full third jet, including any self-cubic from multiple harmonics. A line power cannot replace it. Anchors may be reused across targets in one quadrature layer. Both quadratures are encoded in one operator containing the entire reference.

\begin{theorem}[One fixed-character fiber]\label{thm:spectral}
Fix a known marked positive metric, $d\ge3$, the design of Theorem~\ref{thm:design}, and the character \eqref{eq:character}. For arbitrary $z,w\in\C^S$, positive reference gains $g,g'$, and real means $\mu,\mu'$, if
\begin{equation}\label{eq:full-injective}
\begin{gathered}
\spec H_\alpha(\mu+F_z+R_g)\\
\fin\spec H_\alpha(\mu'+F_w+R_{g'}),
\end{gathered}
\end{equation}
then $\mu=\mu'$, $z=w$, and $g=g'$.
\end{theorem}
This is equality in the prescribed reference coordinates. It is not uniqueness among arbitrary smooth ambient competitors. The reference count is a count of real sinusoidal waves, each with its conjugate Fourier pair; it is not an eigenvalue count or an optimality claim.

\section{Construction and coefficient readout}\label{sec:construction}
\subsection{Layering and integer anchors}
Partition $S$ into $m$ nonempty layers, taking the first label on each occupied reciprocal line in the first layer, the second in the next, and so on. Within a layer no two labels are parallel. Construct the layers for quadratures $q=0,1$ in succession. For a layer $A$, choose one integer anchor $a$ and add $a$ and all $a+h$, $h\in A$, to the reference set.

The anchor is chosen so that no unintended target or older reference lies in $\spanR\{h,a\}$, and no newly added reference lies in a previously designated plane. These requirements exclude finitely many proper affine subspaces. For example, an outside label $k$ belongs to $\spanR\{h,a\}$ only if $a\in\spanR\{h,k\}$; a new label $a+h$ belongs to an older plane $P$ only if $a\in P-h$. Also exclude target lines for $a$ and each $a+h$, and exclude $a\in\R h$. All the excluded sets have dimension at most two, hence are proper for $d\ge3$.

One can choose $a$ effectively by trying
\begin{equation}\label{eq:moment-curve}
a(t)=(t,t^2,\ldots,t^d),\qquad t=1,2,\ldots.
\end{equation}
Every excluded affine set lies in a proper hyperplane. Substitution of \eqref{eq:moment-curve} gives a nonzero polynomial of degree at most $d$, so each such constraint excludes at most $d$ values of $t$. If $H$ constraints have been listed, the first $dH+1$ trials contain a valid choice. This bound concerns anchor search, not spectral resolution.

Within a layer, $a+k$ could lie in the plane for $h\ne k$ only if $k\in\spanR\{h,a\}$, already excluded. Every older reference belongs to a previously selected row plane. Requiring each new reference to avoid every older plane therefore also prevents old--new reference-line collisions. Each quadrature uses $m$ anchors and $M$ moving waves. The total is $2M+2m$, with one consistent global phase assignment even when an anchor serves several labels.

\subsection{The cubic identity}
Fix a row, write $a=a_h^q$, $b=a+h$, and put $A=g_a$, $B=i^qg_b$. On its plane the potential consists of the entire target line together with the two monomial reference lines. After subtracting the three line cubics, the only remaining zero-sum Fourier triples are the six permutations of $(h,a,-b)$ and their conjugates. Consequently,
\begin{equation}\label{eq:cubic}
\begin{aligned}
&\avg{U[P_h^q]^3}-\avg{U[\R h]^3}\\
&\quad-\avg{U[\R a]^3}-\avg{U[\R b]^3}\\
&\hspace{5em}=12\Real(z_h A\overline B).
\end{aligned}
\end{equation}
Other harmonics on $\R h$ do not enter this mixed term because $b-a=h$ exactly. Their self-cubic terms have already been removed.

Distinct lines have disjoint nonzero Fourier supports. Haar orthogonality therefore makes the quadratic derivative energy additive across the three lines, for the common $K$, even when those lines are not geometrically orthogonal. Applying \eqref{eq:jets} to \eqref{eq:cubic} gives
\begin{equation}\label{eq:quadratures}
D_h^q=-2g_ag_b\Real(i^{-q}z_h).
\end{equation}
For $q=0$ and $q=1$ this reads the real and imaginary parts, respectively. Each reference line has power $2g_r^2$; positivity selects its gain. This proves Theorem~\ref{thm:design}.

\section{From one spectrum to the projected data}\label{sec:spectral}
Only low-order finite Fourier information is needed. The argument below keeps the resonant shell sums intact until a finite-dimensional decoding step; no individual winding is assumed measured.

Let $a_j(v)$ be the normalized cell average of the order-$j$ cover heat transport coefficient, with the free Gaussian removed. Divide the one-fiber sine trace by the known physical cell volume $\sqrt{\det G}$. Its positive fronts determine
\begin{equation}\label{eq:shell}
U_j(\ell)=\sum_{Q(v)=\ell^2}\zeta^v a_j(v),\qquad \ell>0.
\end{equation}
Appendix~\ref{app:fronts} gives the normalization and explains why finite spectral discrepancies leave these coefficients unchanged. After stripping the known Riesz prefactors in Appendix~\ref{app:fronts}, $a_0(v)=1$ and $a_1(v)=-\mu$ give $\mu=-U_1(\ell)/U_0(\ell)$, with $U_0(\ell)\ne0$ on every nonempty shell. We henceforth center the potential.

The relevant winding formulas are particularly simple. If $U(x)=\sum_{k\ne0}c_k\ee{k\cdot x}$ and $U_v$ retains the labels with $k\cdot v=0$, then for $v\ne0$ and $n\ge1$,
\begin{equation}\label{eq:winding23}
\begin{aligned}
a_2(nv)&=\tfrac12\avg{U_v^2},\\
a_3(nv)&=J_3(U_v)
 +\frac1{n^2}\sum_{k\cdot v\ne0}
 \frac{|c_k|^2|k|_*^2}{(k\cdot v)^2}.
\end{aligned}
\end{equation}
The derivation is in Appendix~\ref{app:loworder}. For the common allowed signed support $T=\pm(S\cup\mathcal R)$, these functions lie in the complex span of a finite-dimensional $\Q$-space of rational-valued profiles: incidence indicators for reciprocal lines and planes, and inverse squares of nonzero integer dot products. The coefficients in their linear combination contain the physical metric and potential amplitudes. Each profile is polynomial in inverse integer dilation along every ray.

The protected-monomial lemma in Appendix~\ref{app:minor} shows that some finite matrix of shell sums on any such profile space has a nonzero rational Laurent determinant. Algebraic independence of $\zeta$ makes that matrix injective. Equality of \eqref{eq:shell} therefore gives equality of $a_2(v)$ and $a_3(v)$ at every nonzero winding. The argument allows arbitrary real or complex profile coefficients, even if they depend on the character. The minor separates profiles, not individually observed windings within a length shell.

For any designated proper rational line or plane $E$, choose $v\in\Z^d\setminus\{0\}$ annihilating $E$ and no label of the finite allowed support outside $E$. Such a vector exists by avoiding finitely many proper subspaces of the integer lattice in the annihilator. Then $U_v=U[E]$ for every potential in the model. Equation~\eqref{eq:two-dilations} gives its power as $2a_2(v)$ and its complete centered third coefficient as $(4a_3(2v)-a_3(v))/3$. These are analytically decoded winding coefficients, not raw measurements of one or two eigenvalues. Thus the target-line self-cubic required in \eqref{eq:residual} is supplied together with the derivative contribution; it is not inferred from a line power. Theorem~\ref{thm:design} now applies, proving Theorem~\ref{thm:spectral}.

This proof does not resum a formal heat series. It uses finitely many heat orders, while their extraction is from the full exact spectral data. The nonzero finite shell minor does not yield a finite eigenvalue cutoff or a numerical conditioning bound. That distinction motivates the next result.

\section{Finite ordered spectra with edits}\label{sec:finite}
\subsection{An analytic transfer principle}
Let $\mathcal K\subset\R^p$ be compact and semianalytic. Consider
\begin{equation}\label{eq:analytic-family}
H(w)=H_0+V(w),\qquad w\in\mathcal K,
\end{equation}
where $H_0$ is self-adjoint, bounded below, has compact resolvent, and has infinitely many eigenvalues tending to $+\infty$. Assume $V$ is real analytic in operator norm into bounded self-adjoint operators on an open neighborhood of $\mathcal K$, and suppose that
\begin{equation}\label{eq:FD}
\spec H(w)\fin\spec H(v)\quad\Longrightarrow\quad w=v.
\end{equation}
This is the hypothesis containing the inverse problem. For the reference model it is Theorem~\ref{thm:spectral}, with fixed or variable positive gains and mean.

For two ordered lists $x,y$ of length $L>B$, define
\begin{equation}\label{eq:delta}
\delta_{L,B}(x,y)=
 \min_{\substack{i_1<\cdots<i_{L-B}\\j_1<\cdots<j_{L-B}}}
 \max_{1\le r\le L-B}|x_{i_r}-y_{j_r}|.
\end{equation}
Each index lies in $\{1,\ldots,L\}$. The comparison may omit $B$ occurrences from \emph{each} list, using one such budget for the entire prefix. Copies of a repeated eigenvalue count separately. Write $\Lambda_L(w)=(\lambda_1(w),\ldots,\lambda_L(w))$.

\begin{theorem}[Finite-prefix inverse]\label{thm:finite}
Under \eqref{eq:analytic-family}--\eqref{eq:FD}, for every fixed integer $B\ge0$ there exist $L>B$, $C>0$, and $\eta>0$ such that
\begin{equation}\label{eq:holder}
|w-v|\le C\,
 \delta_{L,B}(\Lambda_L(w),\Lambda_L(v))^\eta
\end{equation}
for all $w,v\in\mathcal K$.
\end{theorem}
The proof in Appendix~\ref{app:prefix} uses complete spectral clusters and one total multiplicity budget. A Sylvester-matrix condition expresses that the cumulative cluster polynomials have all but $B$ roots in common, with multiplicity. Noetherianity reduces their analytic germ equations to finitely many. Analytic curve selection and one-parameter Rellich labels transfer these germ identities to complete spectra on one interval. This establishes local finite determination even near a diagonal pair. Compactness then supplies a common $L$, and a subanalytic power inequality gives \eqref{eq:holder}.

The constants depend on the promised compact family and the edit budget, including its metric, character and reference when applied to this model. Global stability refers only to that family. Neither $L$ nor $C,\eta$ is computed. C\^arstea obtains finite scalar measurements from analytic uniqueness on an open domain~\cite[Theorems~3.1 and 4.3]{Carstea2026}; the ordered-spectrum and cumulative-edit argument here uses different data.

\subsection{A fit to noisy, inserted, or deleted levels}
Suppose one acquisition undergoes at most $b$ insertions and deletions in total, followed by errors of magnitude at most $\varepsilon$ in its levels. Sort the result and retain its first $L$ entries $y$. A replacement counts as one deletion and one insertion. An inserted energy may have arbitrary size.

Choose $L,C,\eta$ from Theorem~\ref{thm:finite} with $B=2b$, and fit
\begin{equation}\label{eq:fit}
\widehat w\in\mathop{\rm argmin}_{w\in\mathcal K}
 \delta_{L,b}(\Lambda_L(w),y).
\end{equation}
A minimizer exists by continuity and compactness. The true model has residual at most $\varepsilon$. The two matches to the observed list share at least $L-2b$ indices, so
\begin{equation}\label{eq:noise}
|\widehat w-w_*|\le C(2\varepsilon)^\eta.
\end{equation}
The result needs the unknown sufficient cutoff and the same compact model on both sides. It does not locate edited levels, produce a numerical optimizer, or give a tolerance for perturbing the chosen Bloch character.

For fixed mean and gains, the Euclidean norm of the real and imaginary target coefficients gives
\begin{equation}\label{eq:parseval}
\norm{F_z-F_w}_{L^2(\T^d)}^2=2\sum_{h\in S}|z_h-w_h|^2,
\end{equation}
using normalized Haar measure. Thus \eqref{eq:noise} directly controls the physical potential in that norm. For unknown gains take compact gain intervals bounded away from zero. A bounded mean may be included in the same parameter set.

On the interior of a parameter ball, a dense open regular set has a local Lipschitz inverse. Appendix~\ref{app:regular} gives its derivative criterion and treats repeated levels correctly. This local improvement does not imply a globally positive condition number. The same appendix records why mere smoothness and compactness cannot replace analyticity, and why no universal cutoff or exponent follows from the abstract assumptions.

\section{A finite design example}\label{sec:example}
Consider the seven signed labels on a marked three-torus
\begin{equation}\label{eq:example}
\begin{gathered}
(1,0,0),\ (2,0,0),\ (0,1,0),\ (0,0,3),\\
(1,1,-2),\ (2,2,-4),\ (1,-1,3).
\end{gathered}
\end{equation}
Here $M=7$ and $m=2$, so eighteen reference waves suffice. The first layer has five labels and the second has two. A deterministic search from the retained controls gives the anchors in Table~\ref{tab:anchors}; each moving reference is the anchor plus its target label. The metric is arbitrary and does not enter these integer incidence tests.

\begin{table}[tb]
\centering
\caption{Anchors for \eqref{eq:example}. An anchor is shared within its layer; $q$ specifies the moving-wave coefficient $i^q$ when gains are one.}\label{tab:anchors}
\begin{tabular}{@{}ccrc@{}}
\toprule
Layer & $q$ & $t$ & $a(t)$\\
\midrule
1 & 0 & 2 & $(2,4,8)$\\
1 & 1 & 5 & $(5,25,125)$\\
2 & 0 & 3 & $(3,9,27)$\\
2 & 1 & 6 & $(6,36,216)$\\
\bottomrule
\end{tabular}
\end{table}

The companion includes the design data. The retained DRE6 controls checked the example incidences, both cubic quadratures with target-line subtraction, and separate finite edited-list tests. They neither compute a sufficient continuum eigenvalue cutoff nor test spectral extraction at finite experimental precision. The rapidly growing anchor coordinates also show why wave count alone is an incomplete apparatus cost.

\section{Scope and limitations}\label{sec:limits}
The observed potential includes the reference. Removing it, admitting unregistered harmonics or phases, or fitting an unrestricted competitor changes the problem. The observed row planes must be proper; in two dimensions the same mixed coefficient cannot be accessed by this positive-winding argument. The character, the reference frequencies and the low-order readout are exact mathematical constructions. Neither the non-effective prefix theorem nor the local regular-set estimate controls the precision of the intermediate shell decoding. The companion records source-access limits and retained results for different experiments.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000038&version=1}{Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1214}{merged Lean Pool PR~\#1214} cover B246, the finite reference-bank construction and injectivity in Theorem~1 from supplied projected powers and centered third heat jets, under the stated common-design and positive-gain hypotheses. The full spectral bridge of Theorem~2 and the finite-prefix result have separate scopes.
\par

\section{Formal evidence}\label{sec:formal}
The Lean~4.36.0 packet checks the finite constructor in Theorem~\ref{thm:design}, with two distinct anchors per target, and injectivity from supplied powers on every reference line and full centered third jets on each designated plane and all three of its lines, for strictly positive gains. The terminal declaration states injectivity; \eqref{eq:inverse} follows from the checked power and quadrature identities. Its common real array specializes to the physical cometric. The packet does not extract the mean from the spectrum.

\newpage
The complete spectral-to-projected-data bridge and Theorems~\ref{thm:spectral}--\ref{thm:finite} remain analytic. Other checks establish only separately scoped results. In particular, a free calibration theorem assumes the entire multiplicity-counted zero-potential spectrum and genericity of the first phase only; five points describe a proof stencil. Its pinned parent is absent from the original manuscript ZIP but was matched in the separate case-owned evidence. No joined rebuild was run, and this free result does not remove the marked-metric premise of the nonfree inverse. The companion separates these records from historical conditional checks.

\paragraph{Author contributions and AI assistance.}
Mark Gladden conceived and directed the project at EQP AI, developed its research orchestration and controls, and supervised selection, criticism, formalization and writing. OpenAI models contributed to mathematical proposals and derivations, source comparisons, finite verification code, reviews, formal proofs and drafting. Internal checks do not replace external scholarly review.

\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Positive wave fronts and finite spectral discrepancies}\label{app:fronts}
We record the low-order spectral input rather than treating projected coefficients as raw measurements. Let $V$ be a smooth real periodic potential, and let $\mathcal H_V(t;x,y)$ be its heat kernel on the Euclidean cover, relative to physical volume. At a fixed winding $v$, write
\begin{equation}\label{eq:heat-transport}
\mathcal H_V(t;x,x+v)\sim (4\pi t)^{-d/2}e^{-Q(v)/(4t)}
 \sum_{j\ge0}u_j(x,x+v)t^j,
\qquad a_j(v)=\avg{u_j(x,x+v)}.
\end{equation}
The averaging measure is normalized by the cell volume. Only finite-order expansions are used below.

The eigenvalue multiset determines the distributional sine trace
\begin{equation}\label{eq:sine-trace}
\mathcal S_\alpha(s)=\operatorname{Tr}
 \frac{\sin(s\sqrt{H_\alpha(V)})}{\sqrt{H_\alpha(V)}}.
\end{equation}
At zero and negative eigenvalues the scalar expression is interpreted by its entire power series in the eigenvalue. Put $\operatorname{Vol}_G=\sqrt{\det G}$ and normalize the trace by $\widetilde{\mathcal S}_\alpha=\operatorname{Vol}_G^{-1}\mathcal S_\alpha$. This division converts physical-volume integration to Haar averaging. Let $S_{\mathrm{cov}}$ be the cover sine kernel. For $s>0$, the normalized trace distribution is
\[
 \widetilde{\mathcal S}_\alpha(s)=
 \sum_{v\in\Z^d}\zeta^v\avg{S_{\mathrm{cov}}(s;x,x+v)}.
\]
Splitting the cover integral into translated cells gives the factor $\zeta^v$ from $u(x+v)=\zeta^v u(x)$; finite propagation makes the image sum locally finite in positive time. The flat cover Hadamard parametrix has successive terms
\begin{equation}\label{eq:riesz}
\frac{4^{-j}}{2\pi^{(d-1)/2}}
 u_j(x,y)\,\chi_+^{j+(1-d)/2}\bigl(s^2-|x-y|^2\bigr),
\qquad \chi_+^\nu(t)=\frac{t_+^\nu}{\Gamma(\nu+1)},
\end{equation}
with distributional continuation in $\nu$. The sine kernel has the odd continuation to negative $s$; only its positive fronts are used. Here distances are physical distances, so $|x-(x+v)|^2=Q(v)$. Arbitrarily high regularity of the remainder is obtained by retaining sufficiently many transport terms. This does not assert convergence of the parametrix.

To see why the wave coefficients are the same $u_j$ as in \eqref{eq:heat-transport}, set $r=s^2-|x-y|^2$, $\nu_j=j+(1-d)/2$ and write $H_x=-\Delta_x+V(x)$ in physical orthonormal coordinates. The wave operator on $u_j\chi_+^{\nu_j}(r)$ gives
\[
 4\bigl(j+(x-y)\cdot\nabla_x\bigr)u_j\,\chi_+^{\nu_j-1}(r)
 +(H_xu_j)\,\chi_+^{\nu_j}(r).
\]
With the factor $4^{-j}$ in \eqref{eq:riesz}, cancellation at each order gives the usual heat transport recursion. Compare Eskin and Ralston~\cite{EskinRalston2006}, \S3, (14)--(17), and \S6, (46)--(48), in the arXiv version. Their rectangular boundary problem has additional reflected terms, which are absent in the torus image sum used here.

The normalization can be checked by heat subordination:
\begin{equation}\label{eq:subordination}
e^{-tH}=\frac1{2\sqrt\pi\,t^{3/2}}
 \int_0^\infty s e^{-s^2/(4t)}
 \frac{\sin(s\sqrt H)}{\sqrt H}\,ds.
\end{equation}
Setting $r=s^2-Q(v)$ in a term of \eqref{eq:riesz} returns the corresponding $t^j$ term of \eqref{eq:heat-transport}, including its free Gaussian and factor $(4\pi t)^{-d/2}$. The identities extend to the finitely many negative eigenvalues by the same entire convention.

Near a positive front $s=\ell$, finite propagation permits only finitely many lattice translates. Translates shorter than $\ell$ are smooth there and longer ones contribute no front there. All windings of length $\ell$ contribute the same Riesz distribution and hence occur as the weighted sum
\begin{equation}\label{eq:frontsum}
U_j(\ell)=\sum_{Q(v)=\ell^2}\zeta^v a_j(v).
\end{equation}
The coefficient of $\chi_+^{j+(1-d)/2}(s^2-\ell^2)$ in $\widetilde{\mathcal S}_\alpha$ is exactly $4^{-j}U_j(\ell)/(2\pi^{(d-1)/2})$; in the unnormalized trace it is multiplied by $\operatorname{Vol}_G$. The map $s\mapsto s^2-\ell^2$ is a local smooth coordinate at a positive front. In that coordinate the first nonzero Riesz term has a singularity not shared by the later, more regular terms: a delta derivative for a negative integer exponent, or a one-sided nonsmooth power otherwise (including the step at exponent zero). Subtracting each leading term identifies the next coefficient modulo smooth functions. A parametrix retained to sufficiently high order has remainder more regular than the last term used here. This yields \eqref{eq:shell} without any assumption of simple lattice lengths.

Deleting or inserting finitely many spectral entries changes \eqref{eq:sine-trace} by a finite sum of entire functions of $s$. It leaves every coefficient in \eqref{eq:frontsum} unchanged. Thus equality modulo finite spectral discrepancies is sufficient for the argument. The common metric fixes the cell volume and the list of possible positive lengths.

Since $a_0(v)=1$ and $a_1(v)=-\avg{V}$, it remains to ensure a usable free shell. Each nonempty shell gives the nonzero integer Laurent polynomial $\sum_{Q(v)=\ell^2}Z^v$. Algebraic independence of $\zeta$ makes its value nonzero. After removing the displayed known Riesz prefactors, the ratio $U_1(\ell)/U_0(\ell)$ gives $-\avg{V}$. After subtracting this common mean from both operators, the finite-discrepancy relation is preserved.

\section{Low-order winding identities}\label{app:loworder}
Let $U(x)=\sum_{k\in T}c_k\ee{k\cdot x}$ be a centered real trigonometric polynomial, with finite allowed signed support $T=\pm(S\cup\mathcal R)$ and $c_{-k}=\overline{c_k}$. To display the whole order-three calculation, put
\begin{equation}\label{eq:bridge-covariance}
\mathcal B_K(u,k)=4\pi^2\sum_{a,b=1}^{r}
 \bigl(\min(u_a,u_b)-u_a u_b\bigr)k_a^{\mathsf T}Kk_b .
\end{equation}
The Brownian bridge has covariance $2tK(\min(u_a,u_b)-u_a u_b)$. Spatial averaging of its insertion expansion gives the free-normalized kernel factor
\begin{equation}\label{eq:bridge-series}
\begin{aligned}
\mathcal F_v(t)
&=(4\pi t)^{d/2}e^{Q(v)/(4t)}
  \avg{\mathcal H_U(t;x,x+v)}\\
&=\sum_{r\ge0}\frac{(-t)^r}{r!}
  \sum_{\substack{k_1,\ldots,k_r\in T\\k_1+\cdots+k_r=0}}
  \left(\prod_{a=1}^{r}c_{k_a}\right)
  \int_{[0,1]^r}e^{2\pi i\sum_a(k_a\cdot v)u_a}
                  e^{-t\mathcal B_K(u,k)}\,du .
\end{aligned}
\end{equation}
The $r=0$ term is one. The finite Fourier support and bounded potential justify this positive-time insertion expansion and its finite-order remainders. To read order $j$, expand the last exponential and retain $r+s=j$, where $r$ counts insertions and $s$ counts covariance factors. Centering and spatial averaging remove the one-insertion term. Order two therefore uses $(r,s)=(2,0)$, while order three uses precisely $(3,0)$ and $(2,1)$. This computes transport coefficients; it does not assume that a formal heat asymptotic determines a positive-time kernel.

At second order the pair $(k,-k)$ has phase $e^{2\pi i(k\cdot v)u}$ and simplex weight $1-u$. Its real integral is $1/2$ for $k\cdot v=0$ and zero for a nonzero integer $k\cdot v$. Thus
\begin{equation}\label{eq:a2exact}
a_2(v)=\frac12\sum_{k\cdot v=0}|c_k|^2=\frac12\avg{U_v^2}.
\end{equation}

At third order the three-insertion term can be symmetrized over the unit cube. Integration in each time variable kills a nonzero integer projected frequency. It consequently gives $-\avg{U_v^3}/6$. The pair term with one bridge-covariance factor is
\begin{equation}\label{eq:pair-integral}
-4\pi^2\sum_k |c_k|^2|k|_*^2
 \int_0^1 u(1-u)^2\cos\bigl(2\pi(k\cdot v)u\bigr)\,du.
\end{equation}
Direct integration gives
\begin{equation}\label{eq:pair-values}
\int_0^1 u(1-u)^2\cos(2\pi n u)\,du=
\begin{cases}
1/12,&n=0,\\
-1/(4\pi^2n^2),&n\in\Z\setminus\{0\}.
\end{cases}
\end{equation}
There is no surviving one-insertion derivative term after spatial averaging. Therefore
\begin{equation}\label{eq:a3exact}
a_3(v)=-\frac16\avg{U_v^3}
-\frac{\pi^2}{3}\sum_{k\cdot v=0}|c_k|^2|k|_*^2
+\sum_{k\cdot v\ne0}\frac{|c_k|^2|k|_*^2}{(k\cdot v)^2}.
\end{equation}
Haar orthogonality gives
$\avg{(\nabla U_v)^{\mathsf T}K\nabla U_v}
=4\pi^2\sum_{k\cdot v=0}|c_k|^2|k|_*^2$.
Replacing $v$ by $nv$ in \eqref{eq:a2exact}--\eqref{eq:a3exact} proves \eqref{eq:winding23}.

For this common finite allowed support $T$, an explicit finite-dimensional $\Q$-space of profiles whose complex span contains these functions is generated by
\begin{equation}\label{eq:rationalprofiles}
\one_{k\cdot v=0},\qquad
\one_{k\cdot v=l\cdot v=0},\qquad
r_k(v)=
\begin{cases}
0,& k\cdot v=0,\\
(k\cdot v)^{-2},& k\cdot v\ne0.
\end{cases}
\end{equation}
for the finitely many labels and pairs needed by zero-sum triples in $T$. The values are rational at nonzero integral $v$. Under $v\mapsto nv$, the first two kinds are constant and the last is multiplied by $n^{-2}$. All dependence on the cometric, amplitudes, and powers of $\pi$ is in scalar coefficients. One may select a rational basis of this space using finite evaluation minors. This suffices to compare any two potentials in the prescribed finite model.

For a proper rational subspace $E$, its annihilator has positive rank. Each $k\in T\setminus E$ gives a proper hyperplane in that annihilator. An integer vector outside their finite union can be obtained, for example, by a polynomial integer curve in an integral basis of the annihilator. For this $v$, $U_v=U[E]$. The constant term of \eqref{eq:winding23} is therefore the actual projected $J_3$. If desired, the same identity reads
\begin{equation}\label{eq:two-dilations}
P_2(U[E])=2a_2(v),\qquad
J_3(U[E])=\frac{4a_3(2v)-a_3(v)}3.
\end{equation}
This is an algebraic rewriting of the winding formula, not a statement that two eigenvalues or two raw measurements suffice.

\Needspace{14\baselineskip}
\section{A finite profile space on resonant shells}\label{app:minor}
\begin{lemma}[Protected Laurent monomial]\label{lem:minor}
Let $\mathcal F$ be a finite-dimensional $\Q$-vector space of rational-valued functions on $\Z^d\setminus\{0\}$. Suppose that, along each positive integer ray, every member of a chosen basis is a polynomial in inverse dilation. For any positive definite real $Q$, some square matrix of shell rows
\begin{equation}\label{eq:shell-matrix}
A_\ell(Z)_j=\sum_{Q(v)=\ell^2}f_j(v)Z^v
\end{equation}
has a determinant that is a nonzero rational Laurent polynomial. Thus character-weighted shell sums determine every member of $\mathcal F\otimes_{\Q}\C$ at any algebraically independent unit tuple $\zeta$.
\end{lemma}
\begin{proof}
Let $s=\dim\mathcal F$. Choose $v_1,\ldots,v_s\ne0$ with $\det[f_j(v_i)]\ne0$. Replace them in order by $w_i=n_i v_i$. At the $i$th step the determinant, with previous replacements fixed, is a polynomial in $1/n_i$ that is nonzero at $n_i=1$. Only finitely many positive integers make it vanish. Choose $n_i$ also to give distinct increasing radii and to satisfy
\begin{equation}\label{eq:protect}
Q(w_i+h)\ne Q(w_i)
\quad\text{for }0\ne h\in\Z^d,\quad
|h|_Q\le2\sum_{r<i}|w_r|_Q.
\end{equation}
There are finitely many such $h$. Their equality would require
$2n_i\langle v_i,h\rangle_Q+Q(h)=0$, which excludes at most one positive integer for each $h$, and none when the cross term is zero. Thus all choices are possible.

Consider the determinant of \eqref{eq:shell-matrix} at the radii of the $w_i$. A contribution to the coefficient of $Z^{\sum_i w_i}$ selects $u_i$ with $Q(u_i)=Q(w_i)$ and $\sum_i u_i=\sum_i w_i$. Then
$|u_s-w_s|_Q\le2\sum_{i<s}|w_i|_Q$.
Condition \eqref{eq:protect} forces $u_s=w_s$. Descending in $s$ forces every $u_i=w_i$. The indicated Laurent coefficient is therefore exactly $\det[f_j(w_i)]\ne0$. There is no cancellation from the other, possibly numerous, points on the same shells. The coefficients are rational, so algebraic independence of $\zeta$ prevents the determinant from vanishing after evaluation. The evaluated matrix is then injective even when the unknown profile coefficients are arbitrary complex numbers.
\end{proof}

For \eqref{eq:character}, a rational Laurent relation among $\zeta_1,\ldots,\zeta_d$ would be an algebraic linear relation among exponentials of distinct algebraic numbers $i\sum_j n_j\sqrt{p_j}$. Distinctness follows from rational independence of the square roots of distinct primes. The Lindemann--Weierstrass theorem rules out that relation. Alternatively, almost every unit tuple avoids all nonzero rational Laurent polynomials, by their countability and the measure-zero property of each zero set. These choices work for every marked positive metric because the nonzero determinant has rational coefficients; its selected shell radii may depend on the metric.

Applying the lemma to \eqref{eq:rationalprofiles} recovers the nonzero-winding coefficients required by Section~\ref{sec:spectral}. No limit from finite to infinite Fourier support is taken. The existence of a finite shell-row minor does not estimate how accurately a measured finite spectral window could produce its entries.

\section{Proof of the finite-prefix theorem}\label{app:prefix}
We prove Theorem~\ref{thm:finite} by adapting the classical clean-prefix strategy of Buser--Courtois, Chang--DeTurck, and Dai--Wei~\cite{BuserCourtois1990,ChangDeTurck1989,DaiWei1994}. The use of symmetric cluster functions, Noetherian germs, and analytic continuation is inherited from that work. The conditions below track a bounded cumulative root deficit through Sylvester matrices. Throughout this appendix the edit budget $B$ is fixed: at most $B$ occurrences may remain unmatched on each side across the entire prefix. Abbreviate
$d_L(w,v)=\delta_{L,B}(\Lambda_L(w),\Lambda_L(v))$.

\subsection{Prefix restriction and pairs away from the diagonal}
The discrepancy is continuous as a finite minimum of maxima of continuous eigenvalue differences. It is nondecreasing in $L$ at fixed $B$: in an ordered match of $L-B$ entries, the $r$th retained index on either side is at most $r+B$. The first $l-B$ pairs consequently lie in the first $l$ entries whenever $B<l\le L$.

If $w\ne v$ and $d_l(w,v)=0$ for every $l>B$, the full spectral multisets can differ in at most $B$ occurrences on each side. To see this, choose any finite set of energy sites and then a common cutoff $l$ containing all their copies in both spectra. The excess multiplicities of either side on those sites total at most $B$. Taking all finite sets bounds the full excess multiplicity by $B$. This contradicts \eqref{eq:FD}. Thus some finite prefix excludes each off-diagonal pair, and continuity excludes a neighborhood of that pair.

\subsection{Cumulative cluster polynomials at a diagonal point}
Fix $w_0\in\mathcal K$. List the distinct eigenvalues at $w_0$ and let $n_j$ be the ends of their complete cumulative multiplicity clusters. For a fixed $j$, choose a contour enclosing exactly the first $n_j$ levels at $w_0$. On a neighborhood of $w_0$ the resolvent and its Riesz projection are analytic, and the projection has constant finite rank. In an analytic local trivialization of its range, the compressed spectral block has an analytic monic characteristic polynomial
\begin{equation}\label{eq:clusterpoly}
P_j(w;X)=\prod_{i=1}^{n_j}(X-\lambda_i(w)).
\end{equation}
One may obtain the local block by projecting a fixed finite basis and inverting its coordinate map, or obtain its power traces by contour resolvent integrals. The polynomial coefficients are analytic even when ordered roots are not. The neighborhood and contour may depend on $j$.

For two monic polynomials $P,Q$ of degree $n$, their Sylvester matrix has rank $2n-\deg\gcd(P,Q)$. One proof identifies its kernel with pairs $(A,B)$ of degree less than $n$ satisfying $AP+BQ=0$, divides by the gcd, and uses coprimeness of the remaining factors. Hence at nearby real parameters,
\begin{equation}\label{eq:sylvester}
d_{n_j}(w,v)=0
\quad\Longleftrightarrow\quad
\text{all }(n_j+B+1)\text{-minors of }
\operatorname{Syl}(P_j(w),P_j(v))\text{ vanish},
\end{equation}
when $n_j>B$. This counts common roots with multiplicity. It is a condition on the cumulative polynomial, not a separate budget for every cluster.

In the Noetherian ring of real analytic germs at $(w_0,w_0)$, take the ideal generated by these minors for all $j$ with $n_j>B$. A finite subset of the original minors generates the ideal. Let $n_*$ be the largest cluster end needed by this finite subset; if the ideal is zero, choose any cluster end greater than $B$. On a common neighborhood for the finitely many selected cutoffs, $d_{n_*}=0$ implies the selected minors vanish, by prefix restriction.

Suppose distinct pairs in $\mathcal K^2$ with $d_{n_*}=0$ approach $(w_0,w_0)$. The finite Sylvester condition is analytic and $\mathcal K^2$ is semianalytic. Curve selection gives a real analytic arc $(w(t),v(t))$ through $(w_0,w_0)$ that lies in this off-diagonal locus for $t>0$. It extends through zero in the ambient parameter neighborhood, even if its negative half leaves $\mathcal K^2$. The finitely many selected germs vanish on the arc. Every $j$'s minors therefore vanish as germs on this arc. The original Riesz neighborhoods may shrink with $j$; the vanishing on the one selected arc is a statement about germs, not a simultaneous Riesz neighborhood.

\subsection{From germ equalities to full spectral multisets}
Choose a symmetric interval $I$ about zero on which both arc families are analytic self-adjoint families with common domain. Pull $I$ back by a real analytic diffeomorphism from $\R$ onto $I$, for example $t=\tau\tanh s$ when $I=(-\tau,\tau)$. The Rellich parameterization, in Kriegl and Michor~\cite{KrieglMichor2003}, theorem~(A) and its multiplicity convention, supplies complete analytic eigenvalue labels on the same $I$ for each family after transporting back. These labels are not required to be ordered. The theorem concerns one real parameter, which is why it is applied after curve selection. Bounded perturbation derivatives also bound each eigenvalue-branch derivative by the corresponding operator norm, preventing a branch from escaping to infinite energy in finite interior time.

For each base cluster, take the global labels starting in it at $t=0$. For sufficiently small $|t|$, depending on the cumulative cutoff, their product agrees with $P_j$ along the arc. Over the fraction field of the one-variable real analytic germ ring, \eqref{eq:sylvester} says that the two cumulative products share at least $n_j-B$ linear factors, counted with multiplicity. Two such linear factors agree precisely when their analytic branch germs agree.

Group the labels by their value at $t=0$. Different base clusters cannot share a germ. Within each cluster match identical germs with multiplicity up to the smaller count. The numbers of unmatched labels in the first $j$ clusters are nondecreasing in $j$ and at most $B$ on each side. Therefore globally at most $B$ labels per family remain unmatched. Every matched pair consists of analytic labels defined on the same interval $I$ of that one arc. Equality of their germs makes the labels agree on all of $I$ by the identity theorem, regardless of the size of the original cluster chart. At any positive $t$, later branch crossings do not alter this equality of multisets after the unmatched occurrences are deleted. Hypothesis \eqref{eq:FD} then forces $w(t)=v(t)$, a contradiction.

It follows that some neighborhood of each diagonal pair in $\mathcal K^2$ has no off-diagonal zero of a finite $d_{n_*}$. Together with the off-diagonal neighborhoods already constructed, these neighborhoods cover compact $\mathcal K^2$. A finite subcover and prefix monotonicity give one $L>B$ for which
\begin{equation}\label{eq:zero-set}
d_L(w,v)=0\quad\Longleftrightarrow\quad w=v
\qquad(w,v\in\mathcal K).
\end{equation}

\subsection{A power inequality on the compact family}
A finite ordered eigenvalue list is locally subanalytic. Indeed, enclose it in finitely many complete Riesz clusters with analytic polynomial coefficients and order their real roots by a semialgebraic rule. A final cutoff inside the last cluster is harmless for this assertion. The finite minima and maxima in \eqref{eq:delta} preserve subanalyticity. Its continuous graph over compact $\mathcal K^2$ is compact. The compact subanalytic \L ojasiewicz inequality, for example Bierstone--Milman, Theorem~6.4~\cite{BierstoneMilman1988}, applied to \eqref{eq:zero-set}, gives
$d_L(w,v)\ge c|w-v|^r$ for some $c,r>0$: take $f=d_L$ and $g=|w-v|$ in that theorem. Rearranging gives $|w-v|\le C d_L(w,v)^\eta$ with $C=c^{-1/r}$ and $\eta=1/r$.
This proves Theorem~\ref{thm:finite}. No effective estimate for $L$ or $\eta$ is extracted from Noetherianity or the power inequality.

\subsection{The acquisition budget and the fit}
Suppose a clean infinite ordered spectrum suffers $d$ deletions and $i$ insertions, with $d+i\le b$. In the monotone alignment, the $k$th unchanged occurrence has clean and observed indices at most $k+d$ and $k+i$, respectively. The first $L-\max(d,i)$ such occurrences lie in both prefixes. In particular the two length-$L$ prefixes share at least $L-b$ entries. This overlap is established before noise. Let $x_1\le x_2\le\cdots$ be the full ordered edited list before noise, and let $y_1\le y_2\le\cdots$ be the list after moving every occurrence by at most $\varepsilon$ and sorting. For every $j$,
\[
x_j-\varepsilon\le y_j\le x_j+\varepsilon:
\]
at least $j$ perturbed entries are at most $x_j+\varepsilon$, while at most $j-1$ are strictly below $x_j-\varepsilon$. Thus the bound holds before truncation, including when levels move across the cutoff $L$.

The true model is therefore feasible for \eqref{eq:fit} with residual at most $\varepsilon$. A minimizing fit has the same bound. Its set of retained observed indices intersects the true match in at least $L-2b$ positions; their order is preserved. At those positions the two clean spectral values differ by at most $2\varepsilon$. Applying Theorem~\ref{thm:finite} with $B=2b$ proves \eqref{eq:noise}. This accounting uses one budget for the acquisition and twice that budget when comparing a fit to the truth.

For a specified model point, feasibility of a tolerance can be checked by ordered greedy matching: match the earliest entries if they are within the tolerance; otherwise discard the smaller one. A smaller entry outside tolerance cannot match a later entry on the other side. When a pair is feasible it can replace the first pair of an optimal ordered matching. This gives an $O(L)$ feasibility test per model point, but does not solve the optimization over the model family.

\section{Local conditioning and necessary qualifications}\label{app:regular}
\subsection{A regular-set Lipschitz estimate}
Assume $p\ge1$ and $\operatorname{int}\mathcal K\ne\varnothing$, and set $\Phi(w)=\Lambda_L(w)$ for the $L$ of Theorem~\ref{thm:finite}. On a dense open subset of the interior, the finite eigenvalue list is analytic and its equality pattern is locally constant. This follows by stratifying its finite subanalytic graph, or by separating the locally maximal number of distinct roots in the complete cluster polynomials. Persistent multiple eigenvalues are represented by analytic normalized cluster traces.

For every subset $I\subset\{1,\ldots,L\}$ of size $L-B$, the coordinate map $\Phi_I$ is injective on $\mathcal K$: its equality at two parameters would give $d_L=0$. Its derivative has rank $p$ on a dense open subset of every open analytic cell. Otherwise an open region of constant maximal rank less than $p$ would contradict injectivity by the constant-rank theorem. Intersecting over the finitely many $I$ yields a dense open regular set and implies the dimension constraint $L-B\ge p$.

At a regular point $x$, define
\begin{equation}\label{eq:gain}
\gamma_B(x)=\min_{|u|=1}\ \min_{|I|=L-B}\norm{D\Phi_I(x)u}_\infty
=\min_{|u|=1}\bigl[\text{the $(B+1)$st largest of }|D\lambda_i(x)u|\bigr]>0.
\end{equation}
Pairings $I,J$ whose vectors differ at $x$ cannot minimize $d_L$ sufficiently near $(x,x)$. If they agree at $x$, the fixed local equality pattern makes $\Phi_I=\Phi_J$ nearby. Thus locally it suffices to consider the same subset on both sides. Continuity of the derivatives, after subtracting each fixed derivative at $x$, gives
\begin{equation}\label{eq:local-lip}
\delta_{L,B}(\Lambda_L(w),\Lambda_L(v))
 \ge\tfrac12\gamma_B(x)|w-v|
\end{equation}
in a sufficiently small ball about $x$. The conclusion permits persistent multiplicities but does not include transient crossings or critical points. It supplies neither a positive global $\gamma_B$ nor a computed sufficient prefix.

If an actual potential is within $\tau$ in sup norm of a member of the promised model, min--max puts the clean levels within $\tau$ of that member. The same fitting argument can use $\varepsilon+\tau$ in place of $\varepsilon$. This estimates the fit relative to that model member; it does not identify an arbitrary off-model component.

\subsection{Why smooth compact families are insufficient}
On $\ell^2$, let
\begin{equation}\label{eq:smooth-counter}
H(w)=\diag\bigl(j+\varphi(w-1/j)\bigr)_{j\ge1},\qquad
0\le w\le\tfrac14,
\quad
\varphi(s)=\begin{cases}0,&s\le0,\\ \tfrac14e^{-1/s^2},&s>0.\end{cases}
\end{equation}
This is a smooth operator-norm bounded perturbation of $\diag(j)$. Distinct parameters change every sufficiently high entry, and the disjoint unit-spaced energy bands prevent reindexing from hiding those changes. Thus \eqref{eq:FD} holds. Every finite prefix is nevertheless constant on a nontrivial interval at zero. Compactness and smoothness alone cannot prove Theorem~\ref{thm:finite}.

Even in analytic families, neither a universal cutoff nor a universal exponent follows. For arbitrary integers $T\ge1$ and $k\ge0$, take
\begin{equation}\label{eq:analytic-counter}
\lambda_j(w)=\begin{cases}j,&j\le T,\\j+w^{2k+1},&j>T,\end{cases}
\qquad |w|\le\tfrac14.
\end{equation}
Finite-discrepancy injectivity holds, but no prefix ending at $T$ identifies $w$. An inverse power estimate at zero can have exponent no greater than $1/(2k+1)$. These diagonal examples delimit the abstract transfer principle. They are not lower bounds for the specific periodic Schr\"odinger reference design.

\end{document}